\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,txfonts}
\usepackage{microtype}
\usepackage[top=26mm,bottom=26mm,left=26mm,right=26mm]{geometry}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A conjecture on long cycles in 1-tough graphs},pdfauthor={Bo Ning}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\co}{\omega}
\newcommand{\pc}{\pi}
\newcommand{\sun}{\operatorname{sun}}
\newcommand{\NC}{\mathrm{NC}}
\title{A conjecture on long cycles in $1$-tough graphs}
\author{Bo Ning\thanks{College of Cryptology and Cyber Science and College of Computer Science,
Nankai University, Tianjin 300350, China. \href{mailto:bo.ning@nankai.edu.cn}{\texttt{bo.ning@nankai.edu.cn}}.
The author is partially supported by the National Natural Science Foundation of China
(Grant No.~12371350) and the Fundamental Research Funds for the Central Universities,
Nankai University (Grant No.~63243151).}}
\date{}
\begin{document}
\maketitle
\vspace{-2em}

\begin{abstract}
Bauer, Veldman, Morgana and Schmeichel conjectured that if the degree sum of
any three independent vertices of a $1$-tough graph of order $n\ge3$ is at least
$s\ge n$, then the graph contains a cycle of length at least
$\min\{n,(3n+1)/4+s/6\}$. We prove the conjecture with $s/6$ replaced by
$\lceil s/3\rceil/2$. For every pair of integers $n,s$ with
$s\ge n\ge2\lceil s/3\rceil+5$, we give a graph attaining the resulting
bound rounded up to an integer. In particular, every $1$-tough graph of order $n\ge3$ and minimum
degree at least $n/3$ contains a cycle of length at least $(11n+3)/12$.
\end{abstract}

\section{Introduction}

All graphs in this paper are finite and simple. For a graph $G$ of order $n$, let
$c(G)$, $\delta(G)$ and $\alpha(G)$ denote its circumference, minimum degree
and independence number, respectively. The circumference of $G$ is the
number of vertices in a longest cycle of $G$. We write $\omega(G)$ for
the number of components of $G$. Following Chv\'atal~\cite{Chvatal}, we
say that $G$ is \emph{$1$-tough} if
$\omega(G-S)\le |S|$ for every $S\subseteq V(G)$ with $\omega(G-S)>1$.
For $i=2,3$, let $\sigma_i(G)$ be the minimum degree sum of $i$ independent
vertices of $G$, with $\sigma_i(G)=i(n-\alpha(G))$ if $i>\alpha(G)$, following~\cite[Section~1]{BHV}.
We omit the argument $G$ when it is clear from the context.

Every Hamiltonian graph is $1$-tough, and every $1$-tough graph on at least
three vertices is $2$-connected. Dirac~\cite[Theorems~3 and~4]{Dirac}
proved that every $2$-connected graph of order $n$ has circumference at least
$\min\{n,2\delta\}$. In particular, $\delta\ge n/2$ implies Hamiltonicity.
For $1$-tough graphs, Jung~\cite{Jung} (see also~\cite[Theorem~2]{BVMS}) proved that
$\sigma_2\ge n-4$ suffices for Hamiltonicity when $n\ge11$.
Ainouche and Christofides~\cite[Theorem~3]{AC} proved that every $1$-tough graph of
order $n\ge3$ satisfies $c\ge\min\{n,\sigma_2+1\}$ and conjectured that
the constant $1$ could be replaced by $2$ (see~\cite[Conjecture~2, with $W=\varnothing$]{AC}). Bauer and Schmeichel~\cite{BS} (see also~\cite[Theorem~1]{BVMS} and
\cite[Theorem~7]{BBS})
confirmed this conjecture, obtaining $c\ge\min\{n,\sigma_2+2\}$.

Substituting $2\delta$ for $\sigma_2$ in the last bound gives
$2n/3+2$ when $\delta=n/3$ and $n\ge6$. At this threshold, however,
Bigalke and Jung~\cite{BJ} (see also~\cite[Theorems~14 and~15]{BBS}) obtained more information about the vertices
outside a longest cycle. They showed that if
$G$ is a $1$-tough graph of order $n\ge3$ with $\delta\ge n/3$, then every
longest cycle $C$ of $G$ is dominating, that is, $V(G)\setminus V(C)$ is
independent. They also proved that $G$ is Hamiltonian if, in addition,
$\alpha\le\delta+1$. For every $1$-tough graph of order
$n\ge3$ with $\delta\ge n/3$, Bauer, Veldman and Schmeichel~\cite{BVS} (see also~\cite[Theorem~14]{BVMS})
proved that
\[
 c\ge\min\{n,n+\delta-\alpha+1\}
   \ge\min\{n,n/2+\delta+1\}.
\]
The second inequality follows from $\alpha\le n/2$. If $\alpha\ge2$,
deleting the complement of a maximum independent set leaves $\alpha$
isolated vertices, so toughness gives $\alpha\le n-\alpha$.

Another conjecture of Ainouche and Christofides~\cite[Conjecture~1, with $W=\varnothing$]{AC}
would imply that every $1$-tough graph of order $n\ge3$ with $\sigma_3\ge n$ is Hamiltonian.
Bauer, Veldman, Morgana and Schmeichel~\cite[p.~60]{BVMS} gave counterexamples
to this conjecture. They proved, however, in~\cite[Theorems~5 and~9]{BVMS} that under the same assumptions
every longest cycle is dominating and
\[
 c\ge \min\{n,n+\sigma_3/3-\alpha\}
   \ge \min\{n,n/2+\sigma_3/3\}.
\]
Using $\sigma_3\ge3\delta$ gives $c\ge\min\{n,n/2+\delta\}$
when $\delta\ge n/3$, and in particular $c\ge5n/6$.
Hoa~\cite{Hoa} strengthened the first bound to
$\min\{n,n+\sigma_3/3-\alpha+1\}$, extending the result of
Bauer, Veldman and Schmeichel.

A related approach is to consider the union of the neighbourhoods of
independent vertices. Write $N_G(U)$ for the set of vertices outside
$U$ having a neighbour in $U$, and let $\NC_j(G)$ be the minimum of
$|N_G(U)|$ over all independent $j$-sets $U$, with $\NC_j(G)=n-\alpha$
if $j>\alpha$ (see~\cite[Section~1]{BHV}). For a noncomplete $1$-tough graph with $\sigma_3\ge n$,
Bauer, Fan and Veldman~\cite[Theorem~26]{BFV} proved that $c\ge\min\{n,2q\}$,
where $q$ is the minimum of $|N_G(x)\cup N_G(y)|$ over all pairs
$x,y$ at distance two. Broersma, van den Heuvel and
Veldman~\cite[Theorem~1.4]{BHV} showed that one can replace $\sigma_3/3$ in the
bound of Bauer et al.~\cite{BVMS} by $\NC_j$, where
$j=3\lceil\sigma_3/3\rceil-n+5$ (see Lemma~\ref{bhv} below).
Their result implies (see~\cite[Corollary~1.8]{BHV}) the Hamiltonicity criterion of Flandrin, Jung
and Li~\cite{FJL} involving the common neighbours of three independent
vertices. It also implies a theorem of Fa\ss bender~\cite[Theorem~2, p.~300]{Fass} (see~\cite[Corollary~1.7]{BHV}), who
proved that every $1$-tough graph of order $n\ge13$ with
$\sigma_3\ge(3n-14)/2$ is Hamiltonian.

How long a cycle can one guarantee in terms of $n$ and $\sigma_3$ alone?
The following conjecture appears as Conjecture~1 in the survey of
Bauer, Broersma and Schmeichel~\cite{BBS}.

\begin{conjecture}[Bauer, Veldman, Morgana and Schmeichel~{\cite[Conjecture~3, p.~69]{BVMS}}]\label{conj}
Let $G$ be a $1$-tough graph of order $n\ge3$. If the degree sum of any
three independent vertices of $G$ is at least $s\ge n$, then
\[
 c(G)\ge\min\left\{n,\frac{3n+1}{4}+\frac{s}{6}\right\}.
\]
\end{conjecture}

For the minimum degree version of Conjecture~\ref{conj}, Li~\cite{Li} (see also~\cite[Theorem~18]{BBS})
used a variant of Woodall's hopping lemma~\cite[Lemma~12.3]{Woodall} to prove that
every $1$-tough graph of order $n\ge3$ with $\delta\ge n/3$ satisfies
\[
 c(G)\ge\min\left\{n,\frac{2n+2\delta+1}{3},
                       \frac{3n+2\delta-2}{4}\right\}.
\]
When $\delta=n/3$, the first fraction is $(8n+3)/9$, which determines the asymptotic bound, whereas
Conjecture~\ref{conj} gives $(11n+3)/12$.

Van den Heuvel~\cite[Conjecture~15, p.~93]{Heuvel} stated the bound
with the rounded term $\frac12\lceil\sigma_3/3\rceil$. We prove this
formulation.

\begin{theorem}\label{sum}
Let $G$ be a $1$-tough graph of order $n\ge3$ and let $s\ge n$ be an
integer. If the degree sum of any three independent vertices of $G$ is
at least $s$, then
\[
 c(G)\ge\min\left\{n,\frac{3n+1}{4}
                    +\frac12\left\lceil\frac{s}{3}\right\rceil\right\}.
\]
\end{theorem}

For nonintegral $s$ we may apply Theorem~\ref{sum} with $\lceil s\rceil$, since
degree sums are integers. Taking $s=3\delta$ gives the minimum degree
version stated by Li~\cite[Conjecture~2.11]{LiSurvey}.

\begin{corollary}\label{main}
Let $G$ be a $1$-tough graph of order $n\ge3$ with minimum degree
$\delta\ge n/3$. Then
\[
 c(G)\ge\min\left\{n,\frac{3n+2\delta+1}{4}\right\}
        \ge\frac{11n+3}{12}.
\]
\end{corollary}

Theorem~\ref{sum} also implies the theorems of Jung and Fa\ss bender
mentioned above. Indeed, if $n\ge11$ and $\sigma_2\ge n-4$, then
we have $\sigma_3\ge3\sigma_2/2\ge3(n-4)/2$ by summing over the
three pairs in an independent triple, or by our convention if $\alpha<3$.
Hence $\sigma_3\ge n$ by integrality and
$c\ge n-3/4$. Similarly, if $n\ge13$ and $\sigma_3\ge(3n-14)/2$, then
$\sigma_3\ge n$ and $c\ge n-11/12$. In either case $c=n$.

The ceiling of the bound in Theorem~\ref{sum} is attained whenever
it is less than $n$. We give a variation
of the examples in~\cite[p.~60]{BVMS}. Put $k=\lceil s/3\rceil$ and
$e=3k-s$. By Theorem~\ref{sum}, a longest cycle misses at most
$\max\{0,\lfloor(n-2k-1)/4\rfloor\}$ vertices. Suppose that $n\ge2k+5$
and write
\[
 n=2k+4j+\ell,\qquad j\ge1,\quad 1\le\ell\le4.
\]
Then $k\ge4j+\ell+e$ since $s\ge n$. Let $L$ be obtained from
$K_{2j+\ell}$ by attaching one leaf to each of $2j+1$ distinct vertices.
Take a clique $Q$ of order $k$, an independent set $I$ of order $k-1$
and a copy of $L$, all vertex-disjoint. Join every vertex of $Q$ to every
vertex of $I\cup V(L)$ and delete $e$ edges between a fixed vertex $y\in I$
and $Q$. Denote the resulting graph by $G$. Then $d(y)=k-e$ and every
other vertex has degree at least $k$. Taking $y$ and two other vertices
of $I$ gives $\sigma_3(G)=3k-e=s$.

To see that $G$ is $1$-tough, let $S$ be a separating set. If some vertex
of $Q$ remains, then $y$ must be isolated in $G-S$ and
$\omega(G-S)=2\le k-e\le |S|$. If $V(Q)\subseteq S$, put $u=|S\cap V(L)|$.
All surviving vertices of the clique of $L$ belong to the same component,
and each isolated leaf has lost a distinct neighbour.
Hence $\omega(G-S)\le k-1+u+1\le |S|$.

A \emph{path cover} of a graph is a collection of vertex-disjoint paths
covering all its vertices. We allow paths of order one. Every path cover
of $L$ has at least $j+1$ paths, since each path contains at most two
leaves. Conversely, pair off $2j$ leaves and join each pair by a path
through their neighbours. The remaining leaf and the unused vertices of the
clique of $L$ form one more path. Hence $G-V(Q)$ requires exactly $k+j$
paths. Deleting $V(Q)$ from a cycle meeting $Q$ leaves at most $k$ paths.
Adding the missed vertices outside $Q$ as singletons shows that the cycle
misses at least $j$ vertices. A cycle disjoint from $Q$ misses all $k$
vertices of $Q$. Conversely, omit $j$ vertices of $I$, including $y$.
Each of the remaining $k$ paths has both ends adjacent to all of $Q$.
Alternating these paths with the vertices of $Q$ gives a cycle. Thus
\[
 c(G)=n-j=\left\lceil\frac{3n+1+2k}{4}\right\rceil.
\]
In particular, taking $\ell=1$, $e=0$ and $k=4j+1$ gives equality in
both inequalities of Corollary~\ref{main} for $n=12j+3$.

\section{Sketch of the proof}

In the preceding example the number of vertices missed by a longest
cycle is the difference between the minimum number of paths covering
$G-V(Q)$ and $|V(Q)|$. This suggests looking for a set $A$ in a counterexample such
that the paths covering $G-A$ can be joined through the vertices of $A$.

Let $G$ be a counterexample with as many edges as possible for fixed
$n$ and $s$, and put $r=n-c(G)$. By a theorem of Enomoto, van den Heuvel,
Kaneko and Saito (Lemma~\ref{ehks}), a longest path in $G$ has exactly
one more vertex than a longest cycle. Thus adding a universal vertex
increases the circumference by two. Repeating this operation $r-1$
times gives a graph $G^*$ in which a longest cycle misses just one vertex.
By maximality, adding any missing edge to $G$ increases
$c(G)$, so adding it to $G^*$ gives a Hamilton cycle. Deleting the edge
leaves a spanning path of $G^*$ between its ends.

We apply van den Heuvel's hopping lemma (Lemma~\ref{hop}) to a longest cycle
$C$ missing a vertex of degree at least $s/3$. Starting with the vertices outside $C$, we obtain an independent
set $Y$ whose neighbourhood $X$ lies on $C$. Consider a vertex $x\in X$
missing a vertex $y\in Y$. On a spanning path of $G^*$ from $x$ to $y$,
the predecessors of the neighbours of $x$ in $Y$ must all lie in $X$
and miss $y$. Together with the degree-sum condition, this shows that
each vertex of $X$ is either adjacent to all of $Y$ or has at most $|X|-s/3$
neighbours in $Y$. Let $A$ consist of the vertices of $X$ adjacent to all of $Y$.

Write $a=|A|$ and $F=G-A$. We wish to cover $F$ by at most $a+r-1$
paths whose endvertices are all adjacent to every vertex of $A$.
For a graph $H$, let $\pc(H)$ be the minimum size of a path cover of $H$.
Using Kaneko's theorem on path factors (Lemma~\ref{kaneko}), we bound
$4\pc(H)$ in terms of $|V(H)|$ and the maximum of $\omega(H-U)-|U|$
when $H$ has an edge.
We show that $F$ contains an edge, so toughness gives $4\pc(F)\le n+2a-1$.
This suffices when $a\ge\lceil s/3\rceil$,
since the assumption that $G$ is a counterexample gives
$n\le2\lceil s/3\rceil+4r$. When $a<\lceil s/3\rceil$, we first set aside
at least $\lceil s/3\rceil-a$ vertices of $X\setminus A$. Each of these
vertices can be used to join two single-vertex paths in $Y$, reducing
the upper bound on $4\pc(F)$ by two per vertex.

It remains to choose the endvertices. Let $D$ consist of the vertices
of $F$ missing a neighbour in $A$. By considering the ends of the paths
of $C-X$, we show that $d_F(z)>|D|$ for every $z\in D$. A rotation then
allows us to choose a minimum path cover of $F$ with no endvertex in
$D$. If there are at least $a$ paths, we can join them through $A$ and
the added vertices to obtain a Hamilton cycle of $G^*$. If there are
fewer than $a$ paths, we split some of them to obtain more than $a-r$
and at most $a$ paths with the same property. Joining these paths through
vertices of $A$ gives a cycle in $G$ longer than $C$.

\section{Useful lemmas}

We first recall the Chv\'atal--Erd\H{o}s theorem and a result of
Broersma, van den Heuvel and Veldman on neighbourhood unions.

\begin{lemma}[Chv\'atal and Erd\H{o}s~{\cite[Theorem~1]{CE}}]\label{ce}
Let $G$ be a $k$-connected graph, where $k\ge2$. If $\alpha(G)\le k$,
then $G$ is Hamiltonian.
\end{lemma}

\begin{lemma}[Broersma, van den Heuvel and Veldman~{\cite[Theorem~1.4 and Corollary~1.6]{BHV}}]\label{bhv}
Let $G$ be a $1$-tough graph of order $n\ge3$ with $\sigma_3(G)\ge s\ge n$,
where $s$ is an integer. If $j=3\lceil s/3\rceil-n+5$, then
\[
 c(G)\ge\min\{n,n+\NC_j(G)-\alpha(G)\}\ge\min\{n,2\NC_j(G)\}.
\]
\end{lemma}

For the second inequality, note that $\NC_j(G)\le n-\alpha(G)$, as is
seen by taking a $j$-subset of a maximum independent set when $j\le\alpha(G)$.
We shall use the following consequence to deal with the case $c(G)=n-1$.

\begin{lemma}\label{near}
Let $G$ be a non-Hamiltonian $1$-tough graph of order $n\ge3$ in which
every independent triple has degree sum at least an integer $s\ge n$.
Then $n\ge 2\lceil s/3\rceil+5$.
\end{lemma}
\begin{proof}
Since $G$ is $2$-connected, Lemma~\ref{ce} gives $\alpha(G)\ge3$.
Thus $\sigma_3(G)\ge s$. Suppose that $n\le2\lceil s/3\rceil+4$. Then
$\lceil s/3\rceil\ge\lceil n/2\rceil-2$, whence
$j=3\lceil s/3\rceil-n+5\ge\lceil n/2\rceil-1$.
If $j>\alpha$, then $\NC_j=n-\alpha\ge n/2$. Otherwise, let $I$ be
an independent $j$-set. If $I\cup N_G(I)=V(G)$, then
$|N_G(I)|=n-j\ge n-\alpha\ge n/2$. If not, deleting $N_G(I)$ leaves
the $j$ vertices of $I$ isolated and at least one other component.
It follows from toughness that $|N_G(I)|\ge j+1\ge n/2$.
Thus $\NC_j\ge n/2$ in either case, contrary to Lemma~\ref{bhv}.
\end{proof}

We next give two results concerning longest cycles and longest paths.
The first assertion of the following lemma is~\cite[Theorem~5]{BVMS}.
The proof outline of Theorem~9 in~\cite[p.~68]{BVMS} uses the second
assertion. Both assertions appear in~\cite[Lemma~2.3, p.~30]{BHV}
and~\cite[Theorem~20]{BBS}.

\begin{lemma}[Bauer et al.~{\cite[Theorem~5 and proof of Theorem~9]{BVMS}}]\label{longcycle}
Let $G$ be a $1$-tough graph of order $n\ge3$ with $\sigma_3(G)\ge n$.
Then every longest cycle of $G$ is dominating. Moreover, if $G$ is
non-Hamiltonian, then there is a longest cycle $C$ of $G$ such that
some vertex of $V(G)\setminus V(C)$ has degree at least $\sigma_3(G)/3$.
\end{lemma}

\begin{lemma}[Enomoto, van den Heuvel, Kaneko and Saito~{\cite[Corollary~7(b), p.~216]{EHKS}}]\label{ehks}
Let $G$ be a $1$-tough graph of order $n\ge3$ with $\sigma_3(G)\ge n$.
Then every path in $G$ has at most $c(G)+1$ vertices.
\end{lemma}

For two vertex-disjoint graphs $G$ and $H$, their join $G\vee H$
is obtained from their union by adding all edges between $V(G)$ and $V(H)$.

\begin{lemma}\label{join}
Let $G$ be a $1$-tough graph of order $n\ge3$ with $\sigma_3(G)\ge n$.
For every integer $i\ge0$,
\[
 c(G\vee K_i)=\min\{n+i,c(G)+2i\}.
\]
\end{lemma}
\begin{proof}
Suppose first that $G$ is non-Hamiltonian. By connectedness, an edge
joining a longest cycle to a vertex outside it gives a path on $c(G)+1$
vertices. By Lemma~\ref{ehks} this path is a longest path. Adding a new
vertex adjacent to all vertices of $G$ closes the path into a cycle,
and deleting the new vertex from any cycle containing it leaves a path
in $G$. Thus $c(G\vee K_1)=c(G)+2$. If $G$ is Hamiltonian, then
$c(G\vee K_1)=n+1$.

Every separating set of $G\vee K_1$ contains the new vertex. Deleting
that vertex from the set leaves a separating set of $G$ with the
same number of remaining components, so $G\vee K_1$ is $1$-tough.
Every independent triple lies in $G$ and its degree
sum increases by three. If there is no such triple, our convention
and $\alpha(G\vee K_1)\le(n+1)/2$ also give $\sigma_3(G\vee K_1)\ge n+1$.
The result now follows by induction on $i$.
\end{proof}

Fix an orientation of a cycle $C$. For $x\in V(C)$ let $x^+$ and $x^-$
be the successor and predecessor of $x$ on $C$, respectively.
For $U\subseteq V(C)$, write $U^+=\{x^+:x\in U\}$ and define $U^-$
similarly. We use $u\vec C v$ for the arc from $u$ to $v$ in the
given orientation, including both ends. If $u=v$, this denotes the
single vertex $u$.

\Needspace{9\baselineskip}
The following version of Woodall's hopping lemma~\cite{Woodall} starts
with all vertices outside a longest cycle.

\begin{lemma}[van den Heuvel~{\cite[Lemma~18, pp.~93--95]{Heuvel}}]\label{hop}
Let $G$ be a connected non-Hamiltonian graph containing a cycle.
Suppose every path has at most $c(G)+1$ vertices.
Let $C$ be a longest cycle of $G$ and put
$R=V(G)\setminus V(C)$. Starting with $Y_0=R$, let
\[
 X_i=\bigcup_{y\in Y_{i-1}}(N_G(y)\cap V(C)),\qquad
 Y_i=R\cup(X_i^+\cap X_i^-)\qquad(i\ge1).
\]
Put $X=\bigcup_{i\ge1}X_i$ and $Y=\bigcup_{i\ge0}Y_i$. Then
\[
 X\cap X^+=\varnothing,\qquad Y=R\cup(X^+\cap X^-),\qquad
 Y\text{ is independent},\qquad N_G(Y)=X.
\]
\end{lemma}

Here $Y\setminus R$ is the set denoted by $Y$ in~\cite{Heuvel},
where the length of a path is measured in edges. The set $R$ is
independent, since a nontrivial component of $G-V(C)$ would give a path
on $c(G)+2$ vertices by extending a spanning path of $C$ into that
component. The sets $X_i$ and $Y_i$ increase with $i$. Hence $Y=R\cup(X^+\cap X^-)$. By~\cite[Lemma~18]{Heuvel},
$X\cap X^+=\varnothing$, $Y\setminus R$ is independent and
$N_G(Y\setminus R)\subseteq X$. Since $N_G(R)\subseteq X$ and
$X\cap Y=\varnothing$, the set $Y$ is independent. The reverse inclusion $X\subseteq N_G(Y)$ follows from
the definition of $X$.

For $X\subseteq V(C)$, $C-X$ denotes the graph obtained by deleting $X$
from the cycle $C$. We next bound the degree among certain endvertices
of its path components.

\begin{lemma}\label{endsC}
Let $C$ be a longest cycle of a graph $G$ in which every path has at
most $c(G)+1$ vertices. Suppose that $R=V(G)\setminus V(C)$ has at
least two vertices. Let $A\subseteq X\subseteq V(C)$, where
$X\cap X^+=\varnothing$ and every vertex of $A$ is adjacent to every
vertex of $R$. Let $E$ consist of the endvertices of the nontrivial paths
of $C-X$ whose neighbour in $X$ along $C$ belongs to $A$.
Then each vertex of $E$ has at most one neighbour in $E$.
\end{lemma}
\begin{proof}
If $|A|\le1$, then $|E|\le2$ and we are done. Assume that $|A|\ge2$
and write $c=c(G)$. The sets $E\cap A^+$ and $E\cap A^-$ partition $E$,
since only a singleton component of $C-X$ can have its vertex in
both. Two successors $x^+,w^+\in E$, with $x,w\in A$,
cannot be adjacent. Otherwise deleting $xx^+,ww^+$ from $C$ and adding
$x^+w^+$ gives a path on $V(C)$ with ends $x,w$. Extending this path
at its ends by two distinct vertices of $R$ gives a path on $c+2$
vertices, a contradiction. The same argument applies to two predecessors.

Suppose now that $u=x^+\in E$ and $v=w^-\in E$ are adjacent,
where $x,w\in A$. We claim that $u\vec C v$ contains no vertex of $A$.
This holds if $v=u^+$. Otherwise, deleting $xu,vw$ and adding $uv$
gives a cycle on $u\vec C v$ and a path $w\vec C x$ covering the
remaining vertices of $C$. If the cycle contains $x'\in A$, open it
at $x'$ by deleting an incident edge. Join $x'$ to $x$ through one
vertex of $R$ and append a distinct vertex of $R$ at $w$. This also
works when $w=x$ and $w\vec C x$ consists of that single vertex.
Again we obtain a path on $c+2$ vertices.

Consequently $w$ must be the next vertex of $A$ after $x$ in cyclic
order. Thus $u$ determines $w$ and hence $v$. Similarly, $v$ determines
$u$, proving the lemma.
\end{proof}

We shall use the following consequence of Hall's theorem twice.

\begin{lemma}[Hall~{\cite[Theorem~1, p.~27]{Hall}}]\label{hall}
Let $G$ be a bipartite graph with bipartition $(U,W)$. If
$|N_G(T)|\ge2|T|$ for every $T\subseteq U$, then one can assign two
neighbours in $W$ to each vertex of $U$ so that all the assigned
vertices are distinct.
\end{lemma}

A \emph{sun} is $K_1$, $K_2$, or a graph obtained from a factor-critical
graph of order at least three by attaching one new leaf to each vertex.
A graph is factor-critical if deleting any one vertex leaves a graph
with a perfect matching. Write $\sun(G)$ for the number of components of
$G$ that are suns. 

\begin{lemma}[Kaneko~\cite{Kaneko}, see also~{\cite[Theorem~1]{KKK}}]\label{kaneko}
A graph $G$ has a path cover in which every path has at least three
vertices if and only if $\sun(G-U)\le2|U|$ for every $U\subseteq V(G)$.
\end{lemma}

Recall that $\pc(G)$ denotes the minimum size of a path cover of $G$.
The unique vertex of a path of order one counts as both its endvertices. Put
\[
 \beta(G)=\max_{U\subseteq V(G)}\{\co(G-U)-|U|\}.
\]
Here $\co(\varnothing)=0$. Both $\pc$ and $\beta$ are additive over
components. Each path lies in one component, and the maximum defining
$\beta$ can be taken independently in each component.

\begin{lemma}\label{cover}
If a graph $G$ has at least one edge, then
\[
 4\pc(G)\le |V(G)|+3\beta(G)-1.
\]
\end{lemma}
\begin{proof}
It suffices to prove the inequality for connected graphs of order
$h\ge2$, since $4\pc(K_1)=1+3\beta(K_1)$. We use induction on $h$.

Suppose first that $G$ is a sun with $2j+1$ vertices in its
factor-critical graph and as many leaves. We have
$\pc(G)=j+1$. Each path contains at most two leaves. Conversely, choose
any vertex of the factor-critical graph and use a perfect matching of
the others to form $j$ paths of order four and one of order two, including
the leaves. Thus $4\pc(G)=h+2$ and $\beta(G)\ge1$. The same equality
holds for $K_2$. Notice that in any sun, including $K_1$ and $K_2$, a
prescribed vertex can be made an endvertex of a path in a minimum path
cover. If the prescribed vertex belongs to the factor-critical graph, we
choose it as the unmatched vertex.

Suppose next that $G$ has a path cover in which every path has at
least three vertices. Choose such a cover with the fewest paths.
Let $u$ and $v$ be the numbers of paths whose endvertices are
nonadjacent and adjacent, respectively.
The latter paths can be closed into cycles and opened at any vertex.
Thus no two of these cycles are joined by an edge, and no vertex of
one of them is adjacent to an endvertex of any other path. Moreover, the endvertices
of distinct paths are nonadjacent. In each case such an edge would allow us
to join two paths. Deleting the set $W$ of all internal vertices of
the $u$ paths with nonadjacent ends therefore leaves $2u+v$ components. It follows that
\[
 h+\beta(G)\ge (|W|+2u+3v)+(2u+v-|W|)=4(u+v).
\]
Since $\pc(G)\le u+v$ and $\beta(G)\ge1$, this proves the bound.

Otherwise choose $U$ maximizing $\sun(G-U)-2|U|$. By Lemma~\ref{kaneko} this maximum is positive. Since $G$ is connected and is not a sun,
$U$ is nonempty. For $W\subseteq U$, let $\mathcal N(W)$ consist of the
sun components of $G-U$ having a neighbour in $W$. On restoring $W$,
each sun outside $\mathcal N(W)$ remains a component. The maximality
of the difference gives
\[
 \sun(G-U)-|\mathcal N(W)|-2|U\setminus W|
 \le \sun(G-U)-2|U|.
\]
Thus $|\mathcal N(W)|\ge2|W|$. Applying Lemma~\ref{hall} to the bipartite
graph between $U$ and the sun components of $G-U$ in which adjacency
means that the vertex has a neighbour in the component, we may assign
two such components to each vertex of $U$, all distinct.

In each assigned sun choose a minimum path cover with an end adjacent
to the vertex to which the sun is assigned. Through each vertex of
$U$ we join the two corresponding paths. Writing $H_1,\ldots,H_\ell$
for the components of $G-U$, we obtain
\[
 \pc(G)\le \sum_i\pc(H_i)-|U|,\qquad
 \sum_i\beta(H_i)=\beta(G-U)\le\beta(G)+|U|.
\]
The last inequality follows by including $U$ in the deleted set for
$G$. Applying induction to the nontrivial components and using
$4\pc(K_1)=1+3\beta(K_1)$ for the others gives
\[
 4\pc(G)\le h-|U|+3(\beta(G)+|U|)-4|U|
          =h+3\beta(G)-2|U|.\qedhere
\]
\end{proof}

\Needspace{7\baselineskip}
For $1$-tough graphs we obtain the following consequence.

\begin{lemma}\label{tough}
Let $G$ be a $1$-tough graph of order $n$ and
$\varnothing\ne T\subseteq V(G)$. Then $\beta(G-T)\le |T|$.
If $G-T$ contains an edge, then $4\pc(G-T)\le n+2|T|-1$.
\end{lemma}
\begin{proof}
For every $U\subseteq V(G)\setminus T$, we have
$\co(G-(T\cup U))\le |T|+|U|$, even when at most one component remains.
This proves the first assertion. The second follows from Lemma~\ref{cover},
since $|V(G-T)|=n-|T|$.
\end{proof}

If $G-A$ contains many vertices whose neighbours all lie in a small set
$B$, the following lemma allows us to improve the bound for $\pc(G-A)$
when $|A|<\lceil s/3\rceil$.

\begin{lemma}\label{numberpaths}
Let $G$ be a $1$-tough graph of order $n\ge3$ in which every independent
triple has degree sum at least $s\ge n$. Let $A,B,Y$ be pairwise disjoint
subsets of $V(G)$ such that $Y$ is independent, $N_G(Y)\subseteq A\cup B$
and $|Y|\ge2|B|+3$. If $G-(A\cup B)$ contains an edge, then
\[
 4\pc(G-A)\le n+4|A|-2\lceil s/3\rceil-1.
\]
\end{lemma}
\begin{proof}
Put $a=|A|$ and $F=G-A$.
For $U\subseteq B$ write $N_Y(U)=N_G(U)\cap Y$. Choose $B_0\subseteq B$
maximizing $2|B_0|-|N_Y(B_0)|$. Put $S=B\setminus B_0$ and
$Y'=Y\setminus N_Y(B_0)$. As the maximum is nonnegative, we have
$|Y'|\ge |Y|-2|B|\ge3$. Each vertex of $Y'$ has all its neighbours
in $A\cup S$. Applying the degree-sum hypothesis to three vertices of
$Y'$ gives $3(a+|S|)\ge s$, and hence
\begin{equation}\label{sizeS}
 a+|S|\ge\lceil s/3\rceil.
\end{equation}
For $T\subseteq S$, maximality of $B_0$ gives
\[
 |N_Y(T)\cap Y'|=|N_Y(B_0\cup T)|-|N_Y(B_0)|\ge2|T|.
\]
Thus we can assign two neighbours in $Y'$
to each vertex of $S$, all distinct, by Lemma~\ref{hall}.

All vertices of $Y'$ are isolated in $F-S$. In a minimum path cover
of $F-S$ each of them forms a path by itself. On restoring $S$ we
can therefore join the two assigned paths through each vertex of $S$.
The graph $F-S$ contains $G-(A\cup B)$ and hence an edge.
Applying Lemma~\ref{tough} with $T=A\cup S$, which is nonempty by
\eqref{sizeS}, we obtain
\begin{align*}
 4\pc(F)&\le4\pc(F-S)-4|S|\\
 &\le n+2(a+|S|)-1-4|S|\\
 &=n+2a-2|S|-1\\
 &\le n+4a-2\lceil s/3\rceil-1,
\end{align*}
where the last inequality follows from \eqref{sizeS}.
\end{proof}

Our last lemma allows us to choose the endvertices of the paths in
a minimum path cover.

\begin{lemma}\label{ends}
Let $G$ be a graph and $D\subseteq V(G)$. If $d_G(z)>|D|$ for every
$z\in D$, then $G$ has a minimum path cover with no end in $D$.
\end{lemma}
\begin{proof}
Among all minimum path covers of $G$, choose one for which the union
$L$ of its paths minimizes
$\sum_{v\in D}(2-d_L(v))$. In particular an isolated vertex of $L$
in $D$ contributes two. Suppose $z\in D$ is an end. Orient its path
towards $z$ and all other paths arbitrarily. No neighbour of $z$ can
be an end of a different path, since the two paths could then be joined.

Every neighbour $v$ of $z$ therefore has a successor $v^+$.
If $v^+\ne z$, replace $vv^+$ by $vz$. On the path of $z$ this
reverses the section from $v^+$ to $z$. On another path it joins the
part up to $v$ to the path of $z$ and leaves the part starting at $v^+$
as a path, possibly of order one. In either case the number of paths
is unchanged, $z$ gains one in degree and $v^+$ loses one. The choice of $L$ forces $v^+\in D$.
This also holds if $v^+=z$. The successors are distinct, contrary to $d_G(z)>|D|$.
\end{proof}

\Needspace{12\baselineskip}
\section{Proof of the main result}

\noindent\textit{Proof of Theorem~\ref{sum}.}
Suppose to the contrary that $G$ is a counterexample with as many edges
as possible for fixed $n$ and $s$. Put $d=s/3$, $c=c(G)$ and $r=n-c$.
Since $c<n$ and $4(n-r)<3n+1+2\lceil d\rceil$, we have
\begin{equation}\label{failure}
 2\lceil d\rceil+5\le n\le 2\lceil d\rceil+4r,
\end{equation}
where the first inequality follows from Lemma~\ref{near}. In particular,
$r\ge2$. Since $G$ is $2$-connected and non-Hamiltonian,
Lemma~\ref{ce} gives $\alpha(G)\ge3$. Thus $\sigma_3(G)\ge s$.

Put $G^*=G\vee K_{r-1}$. By Lemma~\ref{join},
$c(G^*)=n+r-2=|V(G^*)|-1$.
For any nonedge $xz$ of $G$, the graph $G+xz$ satisfies the hypotheses
of Theorem~\ref{sum} with the same $s$, since adding an edge preserves
$1$-toughness, creates no new independent triple and does not decrease
any degree. By the choice of $G$,
$c(G+xz)>c$. Also $\sigma_3(G+xz)\ge n$, by our convention if
$\alpha(G+xz)<3$. Thus Lemma~\ref{join} applied to
$G+xz$ shows that $G^*+xz$ is Hamiltonian. Deleting $xz$ from a
Hamilton cycle of $G^*+xz$, which must use this edge, we obtain
\begin{equation}\label{ham}
 \text{a Hamilton $x$--$z$ path in $G^*$ for every nonedge $xz$ of $G$.}
\end{equation}

By Lemma~\ref{longcycle}, we may choose a longest cycle $C$ of $G$ with
a vertex of degree at least $d$ outside $C$. Put $R=V(G)\setminus V(C)$.
By Lemma~\ref{ehks}, every path in $G$ has at most $c+1$ vertices.
Fix an orientation of $C$ and let $X$ and $Y$ be as in Lemma~\ref{hop}.
In particular, $R\subseteq Y$, $Y$ is independent and $N_G(Y)=X$.
Write
\[
 k=|X|,\qquad m=|Y|,\qquad t=k-m,\qquad
 \eta=k-d,\qquad H=G-(X\cup Y).
\]
Since $R\subseteq Y$ contains a vertex of degree at least $d$, we have $\eta\ge0$. The $k$ components of $C-X$
are paths. Exactly $m-r$ of them are single vertices, namely those
of $Y\cap V(C)$. If $H$ were empty, we would have $m=k+r$, contrary
to toughness on deleting $X$. Since $G-X$ consists of $H$ and $m$
isolated vertices, toughness gives $k\ge m+1$, so $t\ge1$. The remaining
$q=k-(m-r)=t+r$ paths cover $H$ and have at least two vertices each.
Let $\lambda$ be the total number of their internal vertices. Then
\[
 |V(H)|=2(t+r)+\lambda,\qquad n=2k+t+2r+\lambda.
\]
Since $k-\lceil d\rceil=\lfloor\eta\rfloor$, it follows from
\eqref{failure} that $t+\lambda+2\lfloor\eta\rfloor\le2r$.
Thus $\lfloor\eta\rfloor\le r-1$ since $t\ge1$. Using
$n\le3d=3(k-\eta)$ as well, we obtain
\begin{equation}\label{numbers}
 \eta<r,\qquad t+\lambda+2\eta<2r+2,\qquad
 m\ge2r+\lambda+3\eta.
\end{equation}

For $S\subseteq V(G)$ write $d_S(v)=|N_G(v)\cap S|$.
We use \eqref{ham} to find a large subset of $X$ complete to $Y$.
For any nonedge $xz$ with $x\in X$ and $z\in V(G)$ we have
\begin{equation}\label{pred}
 d_Y(x)\le k-d_X(z).
\end{equation}
Orient a Hamilton path $P$ of $G^*$ from $x$ to $z$.
For $y\in N_G(x)\cap Y$, let $w$ be its predecessor on $P$. By
Lemma~\ref{hop}, $w$ belongs to $X$ or to the added clique. If $wz$
were an edge, the segment of $P$ from $x$ to $w$, the edge $wz$,
the segment of $P$ from $z$ back to $y$ and the edge $yx$ would form
a Hamilton cycle. The predecessors are distinct and every vertex
of the added clique is adjacent to $z$, so they all lie in
$X\setminus N_G(z)$.

Let
\[
 A=\{x\in X:d_Y(x)>\eta\},\qquad B=X\setminus A,\qquad
 a=|A|,\qquad b=|B|.
\]
For $y\in Y$ let $e(y)=k-d_G(y)$. By Lemma~\ref{hop} and the degree-sum hypothesis, the sum of any
three of these numbers is at most $3\eta$. As $m\ge2r\ge4$, their
average is at most $\eta$ by summing over all triples. Each $e(y)$
is at most $3\eta$ since all are nonnegative.
If $x\in A$ misses $y\in Y$, then \eqref{pred} gives
$e(y)\ge d_Y(x)>\eta$. Thus $x$ misses at most two vertices of $Y$.
Now $d_Y(x)\ge m-2>3\eta$, so \eqref{pred} implies that $A$ is complete
to $Y$. Counting the missing
edges between $B$ and $Y$, we obtain
\begin{equation}\label{smallb}
 b(m-\eta)\le\sum_{y\in Y}e(y)\le m\eta,\qquad
 b\le\tfrac54\eta,
\end{equation}
Here $m>5\eta$ by \eqref{numbers}. In particular,
$a=m+t-b\ge 2r+\lambda+t+7\eta/4>r+1$.

Put $F=G-A$. By \eqref{numbers} and \eqref{smallb},
\[
 m-2b\ge 2r+\lambda+\tfrac12\eta\ge4.
\]
Since $G-(A\cup B)$ contains a nontrivial path of $C-X$, we may apply
Lemma~\ref{numberpaths} to $A,B,Y$. Together with \eqref{failure}, this gives
\[
 4\pc(F)\le n+4a-2\lceil d\rceil-1\le 4(a+r)-1.
\]
Thus $\pc(F)\le a+r-1$.

We next show that the paths can be chosen with both ends adjacent to
all of $A$. Let
\[
 D=\{z\in V(F): A\not\subseteq N_G(z)\}.
\]
Since $A$ is complete to $Y$, we have $D\subseteq B\cup V(H)$.
Write $Z=V(G)\setminus X=Y\cup V(H)$.

We claim that
\begin{equation}\label{baddegree}
 d_Z(z)\ge2r+\lambda+\tfrac32 b\qquad\text{for every }z\in D.
\end{equation}
To see this, let $z\in D$ and choose $x\in A$ with $xz\notin E(G)$.
As $d_Y(x)=m$, it follows from \eqref{pred} that $d_X(z)\le k-m$.
Put $Y_z=Y\setminus N_G(z)$. If $z\in B$, then $d_Y(z)\le\eta$, and
if $z\in V(H)$, then $d_Y(z)=0$. Hence $|Y_z|\ge m-\eta\ge4$.
Each vertex of $B$ misses at least $|Y_z|-\eta$ vertices of $Y_z$.
Counting the missing edges between $B$ and $Y_z$, we see that the
average of $e(y)$ over $Y_z$ is at least
\[
 b\left(1-\frac{\eta}{|Y_z|}\right).
\]
Since $m-\eta>4\eta$, this average is at least $3b/4$.
Choose $y_1,y_2\in Y_z$ with the two largest values of $e$.
Then $e(y_1)+e(y_2)\ge3b/2$. As $z,y_1,y_2$ are independent,
we have
\begin{align*}
 d_Z(z)&=d_G(z)-d_X(z)\\
 &\ge 3d-2k+e(y_1)+e(y_2)-(k-m)\\
 &=m-3\eta+e(y_1)+e(y_2)
 \ge 2r+\lambda+\tfrac32 b,
\end{align*}
where the last inequality follows from \eqref{numbers}.

We next bound $|D|$. Let $E$ be the set of endvertices of the nontrivial
paths of $C-X$ whose neighbour in $X$ along $C$ belongs to $A$.
Since $A$ is complete to $R$ and $r\ge2$, Lemma~\ref{endsC} shows that
each vertex of $E$ has at most one neighbour in $E$. Since each vertex
of $B$ has only two neighbours along $C$, at most $2b$ of the $2q$
endvertices lie outside $E$. Together with the $\lambda$ internal vertices,
these account for all of $V(H)\setminus E$. Thus, for $u\in E$,
\[
 d_Z(u)=d_H(u)\le \lambda+2b+1<2r+\lambda+\tfrac32 b,
\]
where the last inequality follows from $b\le5\eta/4$ and $\eta<r$.
It follows from \eqref{baddegree} that $D\cap E=\varnothing$. As
$D\subseteq B\cup V(H)$, we obtain
\begin{equation}\label{badcount}
 |D|\le\lambda+3b.
\end{equation}

We now finish the proof of Theorem~\ref{sum}. For $z\in D$, it follows
from \eqref{baddegree} and \eqref{badcount} that
\[
 d_F(z)\ge d_Z(z)\ge 2r+\lambda+\tfrac32 b
        >\lambda+3b\ge |D|,
\]
since $3b/2\le15\eta/8<2r$. By Lemma~\ref{ends}, $F$ has a minimum
cover by $p=\pc(F)$ paths whose ends are all adjacent to every
vertex of $A$. Recall that $p\le a+r-1$.

If $p\ge a$, alternate the paths in any order with the vertices of
$A$ and $p-a$ of the $r-1$ added vertices of $G^*$. The resulting
cycle contains all vertices of $G$. Any remaining added vertices
can be inserted into it, contrary to the non-Hamiltonicity of $G^*$.

Suppose that $p<a$. Whenever a path contains an edge with both
ends outside $D$, we may delete the edge to split the path into two
and retain the required property of the endvertices. Continue until we
have $a$ paths or no such edge remains. Let $p'$ be the resulting
number of paths.

We claim that $p'>a-r$. Suppose otherwise. Deleting a vertex from a path increases the number of paths by
at most one. Thus deleting $B$ leaves at most $p'+b$ paths covering $G-X$.
Since $G-X$ consists of $m$ isolated vertices and the nonempty graph
$H$, we have
\[
 m+1\le p'+b\le a-r+b=k-r,
 \qquad\text{and hence}\qquad t\ge r+1.
\]
On the other hand, as $p'<a$, each of the $|V(F)|-p'$ remaining path
edges has an end in $D$. There are at most $2|D|$ such edges. Thus
by \eqref{badcount}, \eqref{numbers} and \eqref{smallb},
\begin{align*}
 0&\ge p'-a+r\ge n-2a+r-2|D|\\
  &\ge t+3r-\lambda-4b\\
  &>2t+r-2+2\eta-4b\\
  &\ge 3(r-\eta)>0,
\end{align*}
a contradiction. We now have $3\le p'\le a$, since $p'>a-r$ and
$a>r+1$. Alternate the $p'$ paths with $p'$ distinct vertices of $A$ to obtain
a cycle of order $n-a+p'>n-r=c$. This final contradiction proves
Theorem~\ref{sum}. \hfill$\blacksquare$

\Needspace{7\baselineskip}
\section*{Declaration on the use of generative AI}

The initial draft and subsequent revisions were generated by ChatGPT
(OpenAI) over dozens of rounds of dialogue in which the author provided
carefully formulated prompts and detailed instructions. The author also
used ChatGPT to explore proof strategies, develop and check arguments,
and locate relevant literature. The author takes responsibility for the
mathematical content of the paper.

\Needspace{7\baselineskip}
\section*{Manuscript status}

The author has yet to undertake a separate revision of the exposition.
The present version may be archived as a record of the research and
used by other researchers, particularly for its methods and lemmas.
The final version will require a close examination of the arguments,
careful revision of the prose, more suitable notation, and simpler
proofs. The author also intends to rewrite the introduction, formulate
new open problems, and discuss related questions so that the paper more
fully reflects the author's own mathematical reasoning and perspective.

The author welcomes collaboration with researchers and graph theory
enthusiasts who can distil new ideas from the proof, substantially
simplify it, pose fruitful questions, or uncover connections with other
problems in combinatorics.


\begin{thebibliography}{99}

\bibitem{AC} A. Ainouche and N. Christofides,
Conditions for the existence of Hamiltonian circuits in graphs based on
vertex degrees, \emph{J. London Math. Soc.} (2) \textbf{32} (1985), 385--391.

\bibitem{BBS} D. Bauer, H. Broersma and E. Schmeichel,
Toughness in graphs---a survey,
\emph{Graphs Combin.} \textbf{22} (2006), 1--35.

\bibitem{BFV} D. Bauer, G. Fan and H. J. Veldman,
Hamiltonian properties of graphs with large neighborhood unions,
\emph{Discrete Math.} \textbf{96} (1991), 33--49.

\bibitem{BS} D. Bauer and E. F. Schmeichel, Long cycles in tough graphs,
Stevens Research Reports in Mathematics 8612, Stevens Institute of
Technology, Hoboken, NJ, 1986.

\bibitem{BVMS} D. Bauer, H. J. Veldman, A. Morgana and E. F. Schmeichel,
Long cycles in graphs with large degree sums,
\emph{Discrete Math.} \textbf{79} (1989/90), 59--70.

\bibitem{BVS} D. Bauer, H. J. Veldman and E. F. Schmeichel,
A generalization of a theorem of Bigalke and Jung,
\emph{Ars Combin.} \textbf{26} (1988), 53--58.

\bibitem{BJ} A. Bigalke and H. A. Jung,
\"Uber Hamiltonsche Kreise und unabh\"angige Ecken in Graphen,
\emph{Monatsh. Math.} \textbf{88} (1979), 195--210.

\bibitem{BHV} H. J. Broersma, J. van den Heuvel and H. J. Veldman,
Long cycles, degree sums and neighborhood unions,
\emph{Discrete Math.} \textbf{121} (1993), 25--35.

\bibitem{Chvatal} V. Chv\'atal,
Tough graphs and Hamiltonian circuits,
\emph{Discrete Math.} \textbf{5} (1973), 215--228.

\bibitem{CE} V. Chv\'atal and P. Erd\H{o}s,
A note on Hamiltonian circuits,
\emph{Discrete Math.} \textbf{2} (1972), 111--113.

\bibitem{Dirac} G. A. Dirac, Some theorems on abstract graphs,
\emph{Proc. London Math. Soc.} (3) \textbf{2} (1952), 69--81.

\bibitem{EHKS} H. Enomoto, J. van den Heuvel, A. Kaneko and A. Saito,
Relative length of long paths and cycles in graphs with large degree sums,
\emph{J. Graph Theory} \textbf{20} (1995), 213--225.

\bibitem{Fass} B. Fa\ss bender, A sufficient condition on degree sums of
independent triples for Hamiltonian cycles in $1$-tough graphs,
\emph{Ars Combin.} \textbf{33} (1992), 300--304.

\bibitem{FJL} E. Flandrin, H. A. Jung and H. Li,
Hamiltonism, degree sum and neighborhood intersections,
\emph{Discrete Math.} \textbf{90} (1991), 41--52.

\bibitem{Hall} P. Hall, On representatives of subsets,
\emph{J. London Math. Soc.} (1) \textbf{10} (1935), 26--30.

\bibitem{Heuvel} J. van den Heuvel,
Long cycles in graphs with large degree sums and neighborhood unions,
\emph{J. Graph Theory} \textbf{21} (1996), 87--102.

\bibitem{Hoa} V. D. Hoa, A sharp lower bound for the circumference of
$1$-tough graphs with large degree sums,
\emph{J. Graph Theory} \textbf{20} (1995), 137--140.

\bibitem{Jung} H. A. Jung, On maximal circuits in finite graphs,
\emph{Ann. Discrete Math.} \textbf{3} (1978), 129--144.

\bibitem{Kaneko} A. Kaneko,
A necessary and sufficient condition for the existence of a path factor
every component of which is a path of length at least two,
\emph{J. Combin. Theory Ser. B} \textbf{88} (2003), 195--218.

\bibitem{KKK} M. Kano, G. Y. Katona and Z. Kir\'aly,
Packing paths of length at least two,
\emph{Discrete Math.} \textbf{283} (2004), 129--135.

\bibitem{Li} H. Li, Circumferences in $1$-tough graphs,
\emph{Discrete Math.} \textbf{146} (1995), 145--151.

\bibitem{LiSurvey} H. Li, Generalizations of Dirac's theorem in Hamiltonian
graph theory---A survey, \emph{Discrete Math.} \textbf{313} (2013), 2034--2053.

\bibitem{Woodall} D. R. Woodall, The binding number of a graph and its Anderson
number, \emph{J. Combin. Theory Ser. B} \textbf{15} (1973), 225--255.
\end{thebibliography}
\end{document}